\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Grassmann Convexity and the Generalized Secant Conjecture from Ordered Positive Flags},
  pdfauthor={Alexander Whatley},
  pdfsubject={Grassmann convexity, total positivity, and real Schubert calculus}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{enumerativeinput}{Enumerative hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Lo}{\operatorname{Lo}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\Wr}{\operatorname{Wr}}

\title{Grassmann Convexity and the Generalized Secant Conjecture\\
from Ordered Positive Flags}
\author{Alexander Whatley}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We deduce the Grassmann convexity conjecture from Qiyue Tang's
simultaneous transversality proposition for ordered positive flags.
For a disconjugate linear differential equation of order $n$ with
continuous real coefficients, the Wronskian of $k$ independent
solutions has at most $k(n-k)$ zeros counted with multiplicity.
We present Tang's conormal argument using the crossing lemma of
Goulart and Saldanha. A local calculation identifies each zero order
with the codimension of a Schubert cell containing one fixed plane.
A positive P\'olya factorization transfers the bound to ordinary
Wronskians, including zeros at the endpoints of a closed interval.

For generalized secant flags on disjoint arcs of a real rational
normal curve, we give an explicit positive bidiagonal factorization
of the change of frame. The formula allows repeated nodes and
arbitrary node order within each arc. Assuming Tang's top-degree
enumerative theorem, it proves the generalized secant conjecture on
Grassmannians for arbitrary Schubert conditions.
\end{abstract}



\section{Introduction and principal results}
\label{sec:intro}

How many zeros can the Wronskian of $k$ independent solutions have
if every nonzero solution of an order-$n$ equation has at most $n-1$
zeros? The Grassmann convexity conjecture
\cite[Conjecture~1.2]{SSS21} gives the bound $k(n-k)$, with
multiplicity. For example, the solutions $t^{n-k},\ldots,t^{n-1}$ of
$y^{(n)}=0$ have Wronskian equal to a nonzero constant times
$t^{k(n-k)}$. Thus even a single zero can attain the bound.
Saldanha, B.~Shapiro and M.~Shapiro \cite{SSS21,SSS23} describe
equivalent flag-convex and finite-word formulations and prove
several cases.

Let $0<k<n$, and let $\Lo_n^1$ be the group of real lower unitriangular
$n\times n$ matrices. A strictly positive Jacobi flow is a curve $A$
satisfying
\begin{equation}
 A'(t)=A(t)B(t),\qquad
 B(t)=\sum_{j=1}^{n-1}\beta_j(t)E_{j+1,j},
 \qquad \beta_j(t)>0,
 \label{eq:flow}
\end{equation}
where $E_{ij}$ is the matrix unit and the controls $\beta_j$ are continuous.
Write $[r]=\{1,\ldots,r\}$ and $X_{I,J}$ for the submatrix with row
set $I$ and column set $J$. For a full-row-rank matrix
$V\in\R^{k\times n}$ set
\begin{equation}
 f(t)=\det\bigl((VA(t))_{[k],[k]}\bigr).
 \label{eq:target}
\end{equation}
When $V=[\,0\ I_k\,]$, this is the southwest $k\times k$ minor of $A$.

Two results in Qiyue Tang's preprint \cite{Tang} enter the argument.
The first, simultaneous transversality at a real common point, bounds
the sum of the codimensions of the Schubert cells containing any one
real plane \cite[Proposition~4.1 and Corollary~4.2]{Tang}.
Section~\ref{sec:flags} gives a proof of the proposition following
Tang's conormal deformation and using the published crossing lemma
of Goulart and Saldanha \cite{GS23}. The second result,
Tang's top-degree enumerative theorem \cite[Theorem~1.2]{Tang}, gives
the number and reality of all complex solutions. We use that result
as an external hypothesis for the secant and total-reality statements.

\begin{theorem}[Grassmannian zero bound]
\label{thm:main}
Let $A:J\to\Lo_n^1$ satisfy
\eqref{eq:flow} on a nondegenerate real interval $J$, with continuous
strictly positive controls, and let $V\in\R^{k\times n}$ have rank
$k$. Every zero of $f$ in \eqref{eq:target} has a finite asymptotic
order, and the sum of these orders is at most $k(n-k)$.

Here a zero has order $r$ if, in the two-sided sense at an interior
point and the one-sided sense at an endpoint,
$f(t_0+h)=ch^r+o(h^r)$ for some $c\ne0$. For smooth controls this agrees
with the ordinary derivative multiplicity.
\end{theorem}

\begin{corollary}[Finite positive words]
\label{cor:discrete}
Let $v_1,\ldots,v_n$ denote the columns of a real $k\times n$ matrix.
Apply a finite sequence of moves $v_j\mapsto v_j+u\,v_{j+1}$,
with $u>0$ and $1\le j<n$. Record the signs of the determinants of
the first $k$ columns of the initial and successive matrices, and
delete the zero entries. The resulting sequence has at most $k(n-k)$
sign changes. The bound is sharp.
\end{corollary}

For smooth locally convex curves, Goulart and Saldanha
\cite[Theorem~4]{GS21} express the multiplicities of southwest
minors in terms of the Bruhat permutation. In Section~\ref{sec:local}
we calculate the leading coefficient for continuous controls and
an arbitrary full-rank $V$. The cell at each zero is the cell of
the same plane $\ker V$, so Tang's codimension bound sums these local
orders over all zero times. Section~\ref{sec:consequences} transfers
the result to the Wronskians in the original conjecture.

The second application concerns flags secant to a rational normal
curve. A generalized secant space is spanned by osculating spaces at
finitely many real points, with prescribed multiplicities. A complete
flag is generalized secant along an interval if every space in the
flag has such a representation with all nodes in the interval
\cite[Section~3.3]{GHHMRT12}. Ordinary secant and osculating flags are
included. Let $\sigma_\lambda$ denote a Schubert class in a
Grassmannian.

\begin{theorem}[Generalized secant intersections]
\label{thm:secant-intro}
Assume \cite[Theorem 1.2]{Tang}. Let
$F_\bullet^1,\ldots,F_\bullet^s$ be generalized secant flags to a
real rational normal curve parametrized by $\mathbb{RP}^1$, each
supported on one of a family of pairwise disjoint proper projective
intervals (arcs).
For partitions $\lambda^i$ with
$\sum_i|\lambda^i|=\dim\Gr(p,n)=p(n-p)$, put
\[
 D=\int_{\Gr(p,n)}\prod_{i=1}^{s}\sigma_{\lambda^i}.
\]
The scheme-theoretic intersection
$\bigcap_i\Omega_{\lambda^i}(F_\bullet^i)$ consists of exactly $D$
reduced points, all real. Every point belongs to each prescribed
open Schubert cell, and the Schubert varieties meet transversely
there. In particular the intersection is empty if $D=0$.
\end{theorem}

This gives the generalized secant assertion of
\cite[Conjecture~3.5]{GHHMRT12} and its formulation with a condition
at infinity in \cite[Conjecture~5.31]{KP}. Karp and Purbhoo
\cite[Theorem~1.8]{KP} proved the divisor case. For distinct nodes
ordered within each block, Fock and Goncharov
\cite[Proposition~9.3]{FG06} prove positivity of the resulting flag
configuration on a convex curve. For the rational normal curve,
Lemma~\ref{lem:nested} supplies a compatible node list for a nested flag, and
Proposition~\ref{prop:newton} factors the transition in Tang's
row convention for every nesting order, including confluent nodes.

\section{Tang's ordered-positive-flag results}
\label{sec:flags}

The Grassmannian $\Gr(p,n)$ parametrizes $p$-planes in $n$-space.
A complete flag is a chain $0=F_0\subset\cdots\subset F_n$ with
$\dim F_j=j$. Schubert conditions impose lower bounds on
$\dim(W\cap F_j)$. For general complex flags, conditions of total
codimension $p(n-p)$ have finitely many solutions, counted with
multiplicity. Real flags can also have nonreal solutions.

\subsection{What ordered positivity means}

We identify column vectors and their transposed rows. An invertible row
frame $G$ represents the complete flag $F_\bullet(G)$ whose $j$th
space is spanned by its first $j$ rows. Let $U_{>0}$ be the set of
upper unitriangular matrices whose minors not forced to vanish by
triangularity are positive. A tuple of flags is \emph{ordered
positive} if it has row representatives $G_i$ satisfying
$G_{i+1}G_i^{-1}\in U_{>0}$ for every $i$, as in
\cite[Definition 1.1]{Tang}.

For example, an upper unitriangular $3\times3$ matrix lies in
$U_{>0}$ exactly when
\[
 \begin{pmatrix}1&a&b\\0&1&c\\0&0&1\end{pmatrix}
 \qquad\text{satisfies}\qquad
 a>0,\quad c>0,\quad 0<b<ac.
\]
The inequality $b<ac$ comes from the minor on rows $1,2$ and columns
$2,3$.
A common change of coordinates $G_i\mapsto G_iH$ preserves the
quotients, so $G_1$ may be normalized to $I$ and the successive
positive quotients then determine the tuple.

In intersection statements $\Gr(p,n)$ is the complex Grassmannian
and real flags are complexified. The dimension bound for a fixed
plane uses its real locus, of real dimension $p(n-p)$.

For $p<n$, a partition $\lambda$ in the $p\times(n-p)$ rectangle
defines the Schubert variety
\[
 \Omega_\lambda(F_\bullet)=
 \bigl\{W\in\Gr(p,n):
 \dim(W\cap F_{n-p+i-\lambda_i})\ge i
 \ \text{for }1\le i\le p\bigr\}.
\]
Its codimension is $|\lambda|$. The actual open Schubert cell of a
plane $W$ with respect to $F_\bullet$ is the unique cell specified by
all the dimensions $\dim(W\cap F_j)$.

\subsection{Simultaneous transversality at a real point}

\begin{proposition}[Tang {\cite[Proposition~4.1]{Tang}}]
\label{prop:tang-local}
Let $F_\bullet(G_1),\ldots,F_\bullet(G_s)$ be ordered positive.
At every real common point of any prescribed real Schubert cells,
their conormal spaces form a direct sum in the cotangent space of
$\Gr(p,n)(\R)$.
\end{proposition}

We give Tang's proof, with the boundary-crossing step supplied by
\cite[Lemma~3.1]{GS23}. The deformation in the proof turns a linear
dependence of conormals into a family of curves with fixed endpoints.
The crossing lemma keeps the leading minors nonzero throughout
this family. Their nonvanishing forces the relation to be trivial.

\begin{proof}
A single cell satisfies the assertion. For $n=2$ the Grassmannian
is a projective line. After $G_1=I$, the first row of $G_i$ is
$(1,x_i)$ with $x_1<\cdots<x_s$. A real common point can therefore
belong to at most one cell of codimension one. We may assume $s\ge2$
and $n\ge3$.

\smallskip\noindent\emph{Interpolating the frames.}
Normalize $G_1=I$ and choose $a<t_1<\cdots<t_s<b$. We first construct
an upper unitriangular $G$ through all $G_i$ with
\[
 G'=XG,\qquad X=\sum_{j=1}^{n-1}w_j E_{j,j+1},\qquad w_j>0 .
\]
Here is the endpoint argument from \cite[Lemma~3.1]{Tang}.
Fix a reduced word $j_1,\ldots,j_N$ for the longest permutation,
where $N=n(n-1)/2$. The map
\[
 (x_1,\ldots,x_N)\longmapsto
 T(x)=\prod_{\ell=1}^N (I+x_\ell E_{j_\ell,j_\ell+1})
\]
gives coordinates on $U_{>0}$. Its inverse is smooth there by the
positive factorization and the rational inverse formulas of
\cite[Theorem~1.5, Proposition~1.7 and Theorem~1.8]{BFZ96}.
For a target $G_{i+1}G_i^{-1}=T(x)$, choose unit-integral
nonnegative smooth bumps in $(t_i,t_{i+1})$ with disjoint supports.
Use them in the chronological order $N,\ldots,1$, adding the
$\ell$th bump with weight $x_\ell$ to control $j_\ell$. For a flow
starting at $I$ the endpoint is exactly $T(x)$, since each active
factor multiplies on the left. Add a constant $\varepsilon$ to every
control. The endpoint depends smoothly on the weights and on
$\varepsilon$ by successive integration. At $\varepsilon=0$ its
derivative in the weights is $dT_x$, which is invertible. The
implicit function theorem gives positive nearby weights attaining
the same target for all sufficiently small $\varepsilon>0$.
Use a single such $\varepsilon$ on the finitely many intervals.
The controls equal $\varepsilon$ on both sides of each $t_i$ and
extend with that value to $a$ and $b$. Solving with $G(t_1)=I$
gives the desired smooth interpolation.

\smallskip\noindent\emph{The conormal relation.}
Fix a common real $p$-plane $W$ and use the right action on row
vectors. The tangent space is $\operatorname{Hom}(W,\R^n/W)$.
The trace pairing identifies its dual with
$\operatorname{Hom}(\R^n/W,W)$, hence with the endomorphisms
$\eta$ of $\R^n$ such that $\operatorname{im}\eta\subset W
\subset\ker\eta$. Any two of these endomorphisms have zero product.
The standard row flag has lower triangular stabilizer, whose orbits
are its Schubert cells. The trace against every lower triangular
matrix vanishes precisely on the strictly lower triangular matrices
$\mathfrak n_-$. Changing coordinates by $v\mapsto vG_i^{-1}$
therefore characterizes the conormals to the $i$th cell by
$G_i\eta G_i^{-1}\in\mathfrak n_-$. A relation among the conormals
would give matrices $\eta_i$ satisfying
\[
 \sum_i\eta_i=0,\qquad \eta_i\eta_j=0\quad\text{for all }i,j,\qquad
 \Delta_i:=G_i\eta_iG_i^{-1}\in\mathfrak n_- .
\]
We show that every $\eta_i$ vanishes.

\smallskip\noindent\emph{A deformation with fixed endpoints.}
Between marked times set
\[
 S(t)=\sum_{t_i<t}\eta_i,\qquad Z(t)=G(t)S(t)G(t)^{-1},\qquad
 M_u(t)=G(t)(I-uS(t)),\quad u\in\R .
\]
Write $+$ and $-$ for right and left limits at a marked time.
Since $S^2=0$, the matrices $M_u$ have determinant one. They satisfy
$M_u'=XM_u$ between marks. At $t_i$ one has
$M_u^+=(I-u\Delta_i)M_u^-$, because $\eta_i S^-=0$.
Moreover $S=0$ near both endpoints.

Factor $M_u=B_uQ_u$ by row Gram--Schmidt, with $B_u$ lower
triangular with positive diagonal and $Q_u\in SO(n)$. Uniqueness
gives $Q_u^+=Q_u^-$ and $B_u^+=(I-u\Delta_i)B_u^-$, so the
diagonal of $B_u$ agrees on both sides. Between marks,
\[
 Q_u'Q_u^T=B_u^{-1}XB_u-B_u^{-1}B_u',\qquad
 (Q_u'Q_u^T)_{j,j+1}
    =w_j\,\frac{(B_u)_{j+1,j+1}}{(B_u)_{jj}}=:\kappa_j>0 .
\]
Lower triangularity gives zeros above the first superdiagonal, and
skew symmetry determines all other entries. The displayed ratios
have matching one-sided limits at each mark, hence so does $Q_u'$.
Thus $Q_u$ is $C^1$ in time and jointly continuous in $(u,t)$,
and every $\kappa_j$ is continuous and positive.

\smallskip\noindent\emph{Boundary crossing and principal minors.}
For $H\in SO(n)$ let $\delta_r(H)$ be its southwest $r\times r$
minor, and let $\Sigma=\{\prod_{r=1}^{n-1}\delta_r=0\}$.
A positive column Frenet curve satisfies
\[
 H^{-1}H'=\sum_{j=1}^{n-1}\kappa_j(E_{j+1,j}-E_{j,j+1}),
 \qquad \kappa_j>0.
\]
We need the following consequence of Goulart and Saldanha's crossing
lemma. If such a curve meets $\Sigma$ at an interior time, every
sufficiently close path in a continuous family must meet $\Sigma$
near that time. Indeed, lift a short segment to $\operatorname{Spin}(n)$.
The inverse image of $\Sigma$ is the union of the Bruhat cells
outside the open stratum, since membership in that stratum is
equivalent to all southwest minors being nonzero. A $C^1$ Frenet
curve with positive continuous coefficients lifts to a locally
convex curve in the sense of \cite{GS23}. By their Lemma~3.1 the
lift just before and just after the hit lies in two different
components of the complement of this union in one neighborhood.
Nearby segments lift into that neighborhood with endpoints still in
those components, and hence also cross. The lifts may be chosen
continuously on a small parameter--time rectangle by the covering
property. This is also the persistence assertion of
\cite[Lemma~3.2]{GS23}. In Tang's triangular coordinates the minimum of the allowable minors
changes from negative to positive near the normalized hit. At a zero of this minimum the
triangular matrix is totally nonnegative and lies on its boundary,
where a southwest minor vanishes \cite[Lemmas~2.2--2.3 and
Theorem~2.4]{Tang}.

To apply this result with the correct minors, take the signed reversal
$P$ with $P_{i,n+1-i}=(-1)^{n-i}$ and all other entries zero.
Reversing the order of $r$ rows cancels the product of the signs
on the last $r$ rows. In particular $\det P=1$ and
$\delta_r(PH)=\det H_{[r],[r]}$. The curves $H_u=PQ_u^T$ have the
positive column Frenet equation above, since
$H_u^{-1}H_u'= -Q_u'Q_u^T$. Their southwest minors are
\[
 \delta_r(H_u)=\det(Q_u)_{[r],[r]}
     =\frac{\det(M_u)_{[r],[r]}}{\prod_{j=1}^r(B_u)_{jj}} .
\]
At $u=0$, and near both endpoints for every $u$, the numerator is one
because $M_u=G$ there. The set of parameters with a hit of $\Sigma$
is closed by compactness of $[a,b]$. All hits are interior, so
persistence makes this set open as well. Since it omits $0$, it is
empty. Finally, $M_u=(I-uZ)G$ with $G$ upper unitriangular. Taking
leading blocks gives, between marks,
\[
 \det(I_r-uZ_{[r],[r]})\ne0
 \qquad (u\in\R,\ 1\le r\le n).
\]
For $r=n$ this also follows from $S^2=0$.

\smallskip\noindent\emph{Eliminating the relation.}
On each interval $Z'=[X,Z]$, or
\[
  Z'_{ij}=w_i Z_{i+1,j}-w_{j-1}Z_{i,j-1},
\]
with terms outside the index range omitted. Suppose columns $1$
through $j-1$ vanish on and below the diagonal, starting with
$j=1$. The leading $j\times j$ determinant above becomes
$1-uZ_{jj}$. Its nonvanishing for every real $u$ forces
$Z_{jj}=0$ identically. For $i\ge j$ the term from column $j-1$
vanishes. Starting at $i=j$, differentiation of $Z_{ij}=0$ now gives
$w_iZ_{i+1,j}=0$ for $i<n$. This proves the induction down column
$j$. Consequently $Z$ is strictly upper triangular on every open
interval and so are its one-sided limits. Their difference at $t_i$
is $\Delta_i$, which is strictly lower triangular. Thus $\Delta_i=0$
and $\eta_i=0$ for each $i$.
\end{proof}

\begin{corollary}[Tang {\cite[Corollary~4.2]{Tang}}]
\label{prop:budget}
For ordered positive real flags and a fixed real $p$-plane $W$, let
$c_i$ be the codimension of the actual Schubert cell of $W$ at the
$i$th flag. Then $\sum_i c_i\le p(n-p)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:tang-local} the cell conormals at $W$ sum
directly. Their dimensions therefore sum to at most the dimension
$p(n-p)$ of the cotangent space at $W$.
\end{proof}

\subsection{The enumerative theorem}

\begin{enumerativeinput}[Tang {\cite[Theorem~1.2]{Tang}}]
For ordered positive flags and partitions of total codimension
$p(n-p)$, the complex Schubert intersection consists of
$D=\int_{\Gr(p,n)}\prod_i\sigma_{\lambda^i}$ reduced real points.
Each point lies in all prescribed open cells, where the varieties
meet transversely. If $D=0$, the intersection is empty.
\end{enumerativeinput}

For example, a divisor in $\Gr(2,4)$ prescribes a line in projective
three-space which the unknown line must meet. Four divisors have
intersection number two. The enumerative statement gives two
distinct real common transversals for any four ordered positive
flags. In general, a count of transverse real points still leaves
open the possibility of a separate complex component.

For $D>0$, Tang starts with flags osculating the rational normal
curve, where the Mukhin--Tarasov--Varchenko theorem
\cite[Corollary~6.3]{MTV09} gives $D$ real transverse points.
The space of positive successive quotients is connected by the
positive factor coordinates. Corollary~\ref{prop:budget} excludes
real boundary solutions, since any deeper cell would push the
sum of codimensions above $p(n-p)$. Local transversality and
compactness of the real Grassmannian then continue the real
solutions as a finite covering of degree $D$.

Over the full complex flag space the universal incidence variety is
irreducible and its generic fiber has $D$ points. At a positive
tuple the $D$ transverse points give $D$ local holomorphic sections.
An additional point would have a neighborhood disjoint from those
sections that meets a generic fiber, contradicting its degree
\cite[Section~5 and Proposition~6.2]{Tang}. For $D=0$, Tang first
adds hyperplane conditions to complete nonzero lower-degree Schubert
products to positive top degree. A first vanishing product in a chain
of successively stronger conditions then has empty intersection by
positivity of proper intersection multiplicities
\cite[Lemma~7.1 and Proposition~7.2]{Tang}. We invoke Tang's global
theorem in Sections~\ref{sec:secant} and \ref{sec:curves}.

\subsection{Flags along a Jacobi flow}

\begin{lemma}[Positive transitions]
\label{lem:transition}
If $A$ satisfies \eqref{eq:flow} and $s<t$, the flags represented by
$G(s)=A(s)^T$ and $G(t)=A(t)^T$ have
$G(t)G(s)^{-1}\in U_{>0}$. Thus every finite increasing tuple of
these flags is ordered positive.
\end{lemma}

\begin{proof}
Set $T(s,t)=A(s)^{-1}A(t)$. Then $T'=TB$, $T(s,s)=I$.
On $\bigwedge^q\R^n$, the additive compound $B^{[q]}$ has a positive
entry for each allowed move replacing an index $j$ by $j+1$, and
otherwise has zero entries. The time-ordered integral expansion of
$\bigwedge^q T$ has nonnegative terms. For any $q$-subsets
$I=(i_1<\cdots<i_q)$ and $J=(j_1<\cdots<j_q)$ with $I\ge J$
componentwise, move the indices of $J$ to those of $I$, rightmost
first, one step at a time. The corresponding iterated integral is
positive. For $I=J$ the identity term is positive. Hence every
allowable lower-triangular minor of $T(s,t)$ is positive.
The asserted quotient is $T(s,t)^T$. This is also
\cite[Lemma 2.1]{Tang}.
\end{proof}

\section{Local order equals Schubert codimension}
\label{sec:local}

Fix $t_0\in J$ and write $M=VA(t_0)$. Its rank is $k$. Let
$I=(i_1<\cdots<i_k)$ be the greedy basis of column indices, where $i_a$ is
the least index at which the first $i_a$ columns of $M$ have rank $a$.
For any increasing $k$-tuple $K=(k_1<\cdots<k_k)$ define
\[
 d(K)=\sum_{a=1}^{k}(k_a-a),
 \qquad
 \Delta_K(M)=\det M_{[k],K}.
\]

\begin{lemma}[Local leading term]
\label{lem:local}
Let $b_j=\beta_j(t_0)>0$, $g_1=1$, and
$g_r=\prod_{j=1}^{r-1}b_j$. Then
\begin{equation}
 f(t_0+h)=c_I\,\Delta_I(M)h^{d(I)}+o(h^{d(I)}),
 \label{eq:leading}
\end{equation}
where $\Delta_I(M)\ne0$ and
\begin{equation}
 c_I=
 \frac{\prod_{a=1}^{k}g_{i_a}}{\prod_{a=1}^{k}g_a}
 \frac{\prod_{a<b}(i_b-i_a)}
      {\prod_{a=1}^{k}(i_a-1)!}>0.
 \label{eq:coefficient}
\end{equation}
In particular, if $f(t_0)=0$ its asymptotic order is $d(I)$.
\end{lemma}

\begin{proof}
Put $T(h)=A(t_0)^{-1}A(t_0+h)$. Repeated integration, using
continuity of the controls, gives for $i>j$
\begin{equation}
 T(h)_{ij}
 =\frac{g_i}{g_j}\frac{h^{i-j}}{(i-j)!}
  +o(h^{i-j}),
 \label{eq:entry}
\end{equation}
while $T(h)_{ii}=1$ and $T(h)_{ij}=0$ for $i<j$. At an endpoint use
a continuous positive extension of the controls.

For a $k$-tuple $K=(k_1<\cdots<k_k)$, the determinant expansion gives
\[
 \det T(h)_{K,[k]}
 =c_Kh^{d(K)}+o(h^{d(K)}),
\]
with $c_K$ defined by \eqref{eq:coefficient} after replacing $I$ by
$K$. Indeed, use $1/m!=0$ for negative integers and the Vandermonde
identity
\[
 \det_{a,b}\!\left(\frac{1}{(k_a-b)!}\right)
 =\frac{\det_{a,b}((k_a-1)_{b-1})}
        {\prod_a(k_a-1)!}
 =\frac{\prod_{a<b}(k_b-k_a)}
        {\prod_a(k_a-1)!},
\]
where $(x)_r=x(x-1)\cdots(x-r+1)$.

Cauchy--Binet gives
\[
 f(t_0+h)
 =\sum_{|K|=k}\Delta_K(M)\det T(h)_{K,[k]}.
\]
The greedy columns form a basis, so $\Delta_I(M)\ne0$. If
$\Delta_K(M)\ne0$, then the first $k_a$ columns have rank at least
$a$, so $k_a\ge i_a$ for every $a$. Thus $d(K)\ge d(I)$, with
equality only for $K=I$. The unique lowest-order nonzero term is
therefore \eqref{eq:leading}. The same formula with $d(I)=0$ gives a
nonzero value at $t_0$.
\end{proof}

\begin{lemma}[Cell codimension]
\label{lem:codim}
Put $W=\ker V$ and
$F_j(t_0)=\Span\{A(t_0)e_1,\ldots,A(t_0)e_j\}$. The actual
Schubert cell containing $W$ relative to this flag has codimension
$d(I)$.
\end{lemma}

\begin{proof}
Set $p=n-k$ and let $H=(h_1<\cdots<h_p)=[n]\setminus I$.
For every $j$,
\[
 \dim(W\cap F_j(t_0))
 =j-\rank M_{[k],[j]}
 =\#\{b:h_b\le j\}.
\]
Thus $H$ is the cell's pivot set. Rightmost-pivot echelon coordinates
in an adapted basis show that the cell has
$\sum_{b=1}^{p}(h_b-b)$ free parameters. Its codimension is
\[
 k(n-k)-\sum_{b=1}^{p}(h_b-b)
 =\sum_{a=1}^{k}(i_a-a),
\]
since $I$ and $H$ partition $[n]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For any finite set $t_1<\cdots<t_m$ of zeros, Lemma
\ref{lem:transition} gives ordered positive flags. Lemmas
\ref{lem:local} and \ref{lem:codim} identify the order at each
$t_i$ with the codimension $c_i\ge1$ of the actual cell of the fixed
plane $W=\ker V$. Corollary~\ref{prop:budget} yields
\[
 \sum_{i=1}^{m}\ord_{t_i}f
 =\sum_{i=1}^{m}c_i\le k(n-k).
\]
There can be no more than $k(n-k)$ distinct zeros. Applying the
inequality to all of them proves the theorem.
\end{proof}

\section{Words, differential equations, and rank}
\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{cor:discrete}]
Suppose first that the starting matrix $V$ has rank $k$. For each
move indexed by $j_s$ with parameter $u_s>0$, choose a smooth
nonnegative bump in $(s-1,s)$ of integral $u_s$ in the $j_s$th
control, all other controls being zero on that support. With initial
condition $A_0(0)=I$, the resulting nonnegative flow satisfies
\[
 A_0(s)=\prod_{r=1}^{s}
 \bigl(I+u_rE_{j_r+1,j_r}\bigr).
\]
Add a common positive background $\varepsilon$ to all controls.
Continuous dependence of solutions on coefficients preserves the
sign of each originally nonzero sample for sufficiently small
$\varepsilon>0$. Every sign change in the zero-deleted list therefore
forces a zero of the strictly positive flow between the corresponding
samples. Those intervals have disjoint interiors, so Theorem
\ref{thm:main} bounds the number of changes.

If $\rank V<k$, right multiplication preserves its rank and all
sampled maximal minors vanish. Sharp examples with $k(n-k)$ changes
are recorded in \cite[Introduction and Section~3]{SSS23}.
\end{proof}

\begin{corollary}[Grassmann convexity for disconjugate equations]
\label{cor:ode}
Let $\mathcal L y=y^{(n)}+\sum_{\ell=0}^{n-1}p_\ell(t)y^{(\ell)}$
have continuous real coefficients on a nondegenerate interval $J$.
Assume that $\mathcal Ly=0$ is disconjugate there, so that every
nonzero solution has at most $n-1$ zeros on $J$, counted with
multiplicity. For any $k$ independent real solutions, their
Wronskian has at most $k(n-k)$ zeros counted with multiplicity on
$J$, including any endpoints belonging to $J$.
\end{corollary}

This is \cite[Conjecture~1.2]{SSS21}. We use the positive factorization
of P\'olya \cite{Polya} and derive the needed form here. Write
$\Wr(f_1,\ldots,f_j)=\det(f_i^{(\ell-1)})_{i,\ell=1}^{j}$.
The order of a Wronskian zero is the order of its first nonzero
local term as in Theorem~\ref{thm:main}. The proof identifies it
also with the weight of the vanishing orders of a basis of the
solution subspace.

\begin{proof}
Fix any finite selection of zero times, and choose a nondegenerate
compact interval $[a,b]\subset J$ containing them. Its endpoints may
be endpoints of $J$.

\smallskip\noindent\emph{A basis with positive initial Wronskians.}
The equation on $[a,b]$ stays disconjugate after a sufficiently small
extension to the left. To see this, extend the coefficients
continuously to $[a-\delta,b]$. If no such shorter extension
were disconjugate, there would be solutions with $n$ zeros, counted
with multiplicity, on $[a-\delta/m,b]$ for arbitrarily large $m$.
Normalize their jets $(y(a),\ldots,y^{(n-1)}(a))$ to have norm one.
A subsequence of the jets converges, and the corresponding solutions
converge in $C^{n-1}[a-\delta,b]$ to a solution with unit initial jet.
Pass to a subsequence on which each of the $n$ ordered zero times
converges. If $r$ of them coalesce at $x\in[a,b]$, repeated Rolle's
theorem gives zeros of every derivative through order $r-1$ tending
to $x$ (a repeated zero already supplies the corresponding derivative
zeros). The limiting solution has at least $n$ zeros with
multiplicity on $[a,b]$, contradicting disconjugacy.

Choose $a_*<a$ in such an extension. Take the fundamental solutions
$u_i$ whose initial jets at $a_*$ are the coordinate vectors
corresponding to derivative orders $n-i$, for $1\le i\le n$.
Put $W_0=1$ and $W_j=\Wr(u_1,\ldots,u_j)$. If $W_j(x)=0$ on
$[a,b]$, a nonzero combination of the first $j$ solutions
vanishes to order at least $j$ at $x$. It already vanishes to order
at least $n-j$ at $a_*$. These are distinct points, contrary to
disconjugacy on $[a_*,b]$. Thus all $W_j$ have constant nonzero
sign on $[a,b]$. Choose the sign of $u_j$ successively so
that $W_j>0$ there.

\smallskip\noindent\emph{The Jacobi flow and the P\'olya weights.}
Let $Y_{ij}=u_i^{(j-1)}$. Its leading principal minors are the
$W_j$, so Gaussian elimination without row exchanges gives
$Y=AR$, where $A$ is lower unitriangular and $R$ is upper triangular
with $r_j:=R_{jj}=W_j/W_{j-1}>0$. These factors are $C^1$ on the
closed interval. The companion equation $Y'=YC$ has
$C_{j+1,j}=1$ for $j<n$, with all remaining entries outside the last
column zero. Hence
\[
 A^{-1}A'=RCR^{-1}-R'R^{-1}.
\]
The left side is strictly lower triangular. On the right, $RCR^{-1}$
vanishes below the first subdiagonal and its $(j+1,j)$ entry is
$r_{j+1}/r_j$. This gives \eqref{eq:flow} with positive continuous
controls
\[
 \beta_j=\frac{r_{j+1}}{r_j}
        =\frac{W_{j+1}W_{j-1}}{W_j^2},\qquad 1\le j<n .
\]
In scalar terms, put $q_0(y)=y/r_1$ and
$q_j(y)=(q_{j-1}(y))'/\beta_j$. For a row $v$ of coefficients
and $y=\sum v_i u_i$, the entries of $vA$ are successively
$q_0(y),\ldots,q_{n-1}(y)$. The first identity follows from $Y=AR$
and the subsequent ones from $A'=AB$. The last entry is constant.
This gives the P\'olya factorization $\mathcal Ly=r_n(q_{n-1}(y))'$.
Indeed, the operator on the right is monic since
$r_1\prod_{j=1}^{n-1}\beta_j=r_n$, and annihilates the fundamental
system. The invertible jet matrix then identifies its coefficients
with those of $\mathcal L$. The differentiations use
$u_i\in C^n$, $W_j,r_j\in C^{n-j+1}$ and $\beta_j\in C^{n-j}$.

\smallskip\noindent\emph{Ordinary Wronskians and endpoint orders.}
Write the given solutions $y_1,\ldots,y_k$ as the rows of a rank-$k$
coefficient matrix $V$ in the $u$-basis. The first $k$ columns of
$VY=VAR$ give the exact identity
\begin{equation}
 \Wr(y_1,\ldots,y_k)(t)
 =\Bigl(\prod_{j=1}^k r_j(t)\Bigr)
       \det\bigl((VA(t))_{[k],[k]}\bigr)
 =W_k(t)\det\bigl((VA(t))_{[k],[k]}\bigr).
 \label{eq:wronskian-minor}
\end{equation}
Since $W_k(t)>0$ also at $a$ and $b$, multiplication by $W_k$
preserves every leading order, using the one-sided expansion at an
endpoint. More explicitly, at a fixed $t_0$ choose a basis of the
span of the $y_i$ in echelon form on their jets, with distinct
vanishing orders $0\le e_1<\cdots<e_k\le n-1$. The first $j$
columns of $VY(t_0)$ and $VA(t_0)$ have the same rank because the
leading $j\times j$ block of $R(t_0)$ is invertible. Their greedy
pivot indices are consequently $e_i+1$, and
Lemma~\ref{lem:local} gives the multiplicity
$\sum_{i=1}^k(e_i-i+1)$. This description uses only jets through
order $n-1$, even when the Wronskian has higher order of vanishing.
Theorem~\ref{thm:main} bounds the sum for the selected zeros by
$k(n-k)$. Applying it to every finite selection proves the assertion
on $J$.
\end{proof}

\begin{corollary}[A finite regular rank]
\label{cor:rank}
Let $\mathcal C^*$ be the set of
real $k\times n$ matrices all of whose maximal minors are nonzero.
There is a function $R:\mathcal C^*\to\{0,\ldots,k(n-k)\}$ that is
nonincreasing under each positive elementary move remaining in
$\mathcal C^*$ and decreases strictly whenever the leading minor
changes sign. Moreover $R(VD)=R(V)$ for every positive diagonal $D$.
\end{corollary}

\begin{proof}
Define $R(V)$ to be the maximum number of future leading-minor sign
changes over finite positive words whose sampled matrices lie in
$\mathcal C^*$. The set of possible values is a nonempty bounded
subset of the nonnegative integers, so its maximum exists. Concatenation
proves monotonicity and strict decrease on a sign-changing move.
Positive diagonal rescaling gives a bijection of such words after
rescaling each positive move parameter. This is the rank construction
in \cite[Lemma 3]{SSS23}, with its range now bounded by Corollary~\ref{cor:discrete}.
\end{proof}

\section{Separated secant flags}
\label{sec:secant}

We now construct row frames for generalized secant flags. The
order of the nodes records the order in which the spaces of a flag
grow. It can differ from their order on the real line.

Let $\gamma(t)=(1,t,\ldots,t^{n-1})$ and, for a list
$a=(a_1,\ldots,a_{n-1})$, define an upper unitriangular matrix
$\DD(a)$ as follows. Its $i$th row for $i<n$ is the vector of divided
differences $\gamma[a_1,\ldots,a_i]$. Its last row is $e_n^T$.
Repeated nodes give confluent divided differences. To identify row
spans, pair each row with the coefficients of a polynomial of degree
less than $n$. Its first $i$ Newton coefficients vanish exactly when
it is divisible by $\prod_{\ell=1}^i(z-a_\ell)$. This is also the
annihilator of all the evaluation and derivative rows prescribed by
these $i$ nodes. The first $i$ rows of $\DD(a)$ therefore span the
corresponding generalized secant space.

\begin{lemma}[Nested node lists]
\label{lem:nested}
Every generalized secant complete flag to $\gamma$ along an interval
has a representation by such a node list, with all nodes in the
interval.
\end{lemma}

\begin{proof}
Combine repeated occurrences of an osculating space at a node by
retaining the longest jet there. A node of multiplicity $r$ then
gives $\gamma,\gamma',\ldots,\gamma^{(r-1)}$. If the total
multiplicity is $m$, the annihilating polynomials of degree less
than $n$ are precisely the multiples of the degree-$m$ node
polynomial. Their space has dimension $\max(n-m,0)$, so the jets
span a space of dimension $\min(n,m)$. In particular a proper
$i$-plane requires exactly $i$ nodes counted with multiplicity.

For consecutive spaces of dimensions $i$ and $i+1<n$, the union of their node
multisets, with multiplicities given by the maxima, spans their sum.
If the union had more than $i+1$ elements, those jets would span a
space of dimension greater than $i+1$ (at least $i+2$ when $i+1<n$),
contradicting containment. Hence the $i$-node multiset is contained
in the $(i+1)$-node multiset. Listing the nodes in the order in which
they are added gives the desired representation. The last ambient
space requires no node.
\end{proof}

\begin{proposition}[Separated-node transition]
\label{prop:newton}
Let $a=(a_1,\ldots,a_{n-1})$ and $b=(b_1,\ldots,b_{n-1})$ be real
lists, with $a_r<b_s$ for every $r,s$. Define
\[
 B_r=I+\sum_{i=r}^{n-1}
             (b_{i-r+1}-a_r)E_{i,i+1},
 \qquad 1\le r<n.
\]
Then
\begin{equation}
 \DD(b)\DD(a)^{-1}=B_1B_2\cdots B_{n-1}\in U_{>0}.
 \label{eq:newton}
\end{equation}
No ordering or distinctness within either list is required.
\end{proposition}

\begin{proof}
For $j\ge1$ set
$P_{j-1}^a(z)=\prod_{r=1}^{j-1}(z-a_r)$, with $P_0^a=1$.
The columns of $\DD(a)^{-1}$ are the monomial coefficient vectors of
$P_{j-1}^a$. Indeed, the $i$th divided difference vanishes when $i<j$,
the $j$th equals $1$, and later ones vanish by degree. Pad the node
list $b$ with an arbitrary $b_n$. The $n$th divided difference of
$\gamma$ is $e_n^T$, independently of this choice. Consequently
\[
 \bigl(\DD(b)\DD(a)^{-1}\bigr)_{ij}
 =[b_1,\ldots,b_i]P_{j-1}^a.
\]

Write $a'=(a_2,\ldots,a_{n-1})$ and
$b'=(b_1,\ldots,b_{n-2})$. The divided-difference product identity
\[
 [b_1,\ldots,b_i]\bigl((z-a_1)q(z)\bigr)
 =[b_1,\ldots,b_{i-1}]q
 +(b_i-a_1)[b_1,\ldots,b_i]q
\]
(with the first term zero for $i=1$) and induction on $n$, starting
from $\DD(\varnothing)=(1)$, give
\[
 \DD(b)\DD(a)^{-1}
 =B_1\bigl(1\oplus(\DD(b')\DD(a')^{-1})\bigr)
 =B_1B_2\cdots B_{n-1}.
\]
The identity also holds for repeated nodes by continuity, or by
confluent divided differences.

Each coefficient $b_{i-r+1}-a_r$ is positive. Moreover
\[
 B_r=\prod_{i=n-1}^{r}
  \bigl(I+(b_{i-r+1}-a_r)E_{i,i+1}\bigr),
\]
where the indices in each product decrease. The concatenated indices
\[
 (n-1,n-2,\ldots,1),\
 (n-1,n-2,\ldots,2),\ \ldots,\ (n-1)
\]
form a reduced word for the longest permutation. Indeed, the first
block moves the last symbol to the first position, and each
successive block moves the last remaining symbol to the next
position. This reverses all $n$ symbols in $\binom n2$ adjacent
swaps. The positive parametrization of
\cite[Proposition~1.7]{BFZ96} therefore places the product in $U_{>0}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:secant-intro}]
For each flag shrink its supporting arc to a compact subarc
containing all its nodes. A singleton is allowed. These compact
subarcs are pairwise disjoint and leave a point of $\mathbb{RP}^1$
outside their union. Send that point to infinity by a real projective
change of parameter. On degree-$(n-1)$ binary forms this induces a
single invertible ambient linear map. It carries every jet span to
the jet span of the same order, by the chain rule in a local
coordinate. We may therefore work in the resulting affine chart.

Order the compact intervals from left to right and use
Lemma~\ref{lem:nested} to choose a frame $\DD(a^{(i)})$ for each
flag. Every node of a later flag is larger than every node of an
earlier one. Proposition~\ref{prop:newton} gives ordered positivity
in the row convention of Section~\ref{sec:flags}. Tang's enumerative
theorem \cite[Theorem~1.2]{Tang} gives the asserted intersection
scheme. The common ambient change of coordinates preserves this
scheme and its real structure.
\end{proof}

\begin{corollary}[The form with an infinity condition]
\label{cor:kp}
Assume \cite[Theorem 1.2]{Tang}. Let $\nu$ be a partition in the
$p\times(n-p)$ rectangle and let $\mu^1,\ldots,\mu^s$ be partitions
with $\sum_i|\mu^i|=|\nu|$. For generalized secant flags
$F_\bullet^i$ along pairwise disjoint real intervals, let
$F_\bullet(\infty)$ be the osculating flag at infinity and let
$\nu^\vee=(n-p-\nu_p,\ldots,n-p-\nu_1)$. Then
\[
 \Omega_{\nu^\vee}(F_\bullet(\infty))\cap
 \bigcap_i\Omega_{\mu^i}(F_\bullet^i)
\]
has exactly $c^\nu_{\mu^1,\ldots,\mu^s}$ reduced points, all real,
where $c^\nu_{\mu^1,\ldots,\mu^s}$ is the coefficient of $s_\nu$
in $\prod_i s_{\mu^i}$. This is the general secant statement in
\cite[Conjecture 5.31]{KP}.
\end{corollary}

\begin{proof}
Take compact affine intervals containing the finitely many nodes
and adjoin the singleton arc $\{\infty\}$ with its osculating flag.
Theorem~\ref{thm:secant-intro} applies. With the partition convention
of \cite[Section~2.2.1, after (2.11)]{KP}, their fixed Schubert
variety $\overline{\mathcal X}^{\nu}$ equals
$\Omega_{\nu^\vee}(F_\bullet(\infty))$. Its class is Poincar\'e dual
to $\sigma_\nu$, so the intersection number equals the coefficient
$c^\nu_{\mu^1,\ldots,\mu^s}$.
\end{proof}

\section{Further consequences and scope}
\label{sec:curves}

\begin{corollary}[Schubert problems along positive flows]
\label{cor:curve}
Assume \cite[Theorem 1.2]{Tang}. For the flags of any strictly
positive Jacobi flow \eqref{eq:flow}, every top-degree Grassmannian
Schubert problem imposed at distinct times has the expected number of
solutions, all real and reduced.
\end{corollary}

\begin{proof}
Order the marked times increasingly. Lemma~\ref{lem:transition}
makes their flags ordered positive, so the assertion follows from
\cite[Theorem~1.2]{Tang}.
\end{proof}

\paragraph{Osculating planes of a convex curve.}
Boris Shapiro's total-reality conjecture, formulated in
\cite[Conjecture~5.32]{KP}, concerns $p(n-p)$ divisor conditions
on $\Gr(p,n)$. The prescribed $(n-p)$-planes osculate a curve
$\rho$ for which the vectors at every $n$ distinct parameters are
linearly independent. Corollary~\ref{cor:curve} gives the
positive-flow case, and also allows Schubert conditions of higher
codimension. Indeed, if $A$ is a smooth strictly positive Jacobi
flow and $\rho=Ae_1$, successive differentiation of
$(Ae_j)'=\beta_jAe_{j+1}$ for $j<n$ shows that
$\rho,\rho',\ldots,\rho^{(r-1)}$ span the first $r$ columns of $A$.
The coefficient of $Ae_r$ in $\rho^{(r-1)}$ is
$\beta_1\cdots\beta_{r-1}>0$. Theorem~\ref{thm:main} for $k=1$
shows that every nonzero linear functional has at most $n-1$ zeros
on $\rho$. Thus the required distinct-point convexity holds.

For a merely continuous convex curve the choice of osculating plane
requires care. Fock and Goncharov \cite[Theorem~9.4(b)]{FG06} give
positive configurations for the right osculating flags, and likewise
for the left ones. Here is the change to our conventions. Given
marked parameters on $\R$, take one additional earlier parameter.
In the column convention of \cite[Definition~1.4]{FG06}, normalize
its flag to the standard flag and the first marked flag to the
opposite flag. If $J_0$ is the reversal permutation matrix, column
frames of the marked flags can then be taken as
\[
 J_0,\quad U_1J_0,\quad U_1U_2J_0,\quad\ldots,\qquad U_i\in U_{>0}.
\]
After transposition, the successive left quotients are
$J_0U_i^TJ_0$. These belong to $U_{>0}$, since reversing the row
and column orders of each transposed minor contributes equal signs.
Consequently the same conditional divisor conclusion holds whenever
each prescribed plane is the $(n-p)$-step of the right osculating
flag, or all are taken from the left flags. For example, at a point
with a $C^{n-p-1}$ local lift whose first $n-p$ jet vectors are
independent, that step is the classical osculating plane. Divided
differences of the lift at coalescing points from either side tend to
the successive derivatives divided by their factorials. This identifies
the plane at such points without a regularity assumption away from
the marked parameters.

\begin{corollary}[Total number of southwest-minor zeros]
\label{cor:total}
For a smooth strictly
flag-convex curve $A:J\to\Lo_n^1$ and any $L\in\Lo_n^1$, the sum
over $1\le k<n$ of the multiplicities of the zeros of the southwest
$k\times k$ minors of $LA(t)$ is at most
\[
 \sum_{k=1}^{n-1}k(n-k)=\frac{n^3-n}{6}.
\]
For every such $A$ on a nondegenerate interval, a suitable $L$ attains
this sum with all zeros simple and pairwise distinct.
\end{corollary}

\begin{proof}
For each $k$, use Theorem~\ref{thm:main} with $V$ equal to the last
$k$ rows of $L$. The matching simultaneous lower construction is
\cite[Theorem 2]{SSS21}.
\end{proof}

\begin{remark}[Positive-dimensional intersections]
\label{rem:positive-dimensional}
Tang also determines when these ordered positive families give
positive-dimensional intersections \cite[Lemma~7.1 and Proposition~7.2]{Tang}.
When the Schubert class product
is nonzero and the total codimension is at most $p(n-p)$, the
intersection support is pure of the expected dimension and every
irreducible component contains a real point. When the product is
zero under the same codimension hypothesis, the intersection is
empty.
\end{remark}

\section*{Acknowledgments}
The author thanks Boris Shapiro and Michael Shapiro for their feedback
on the Grassmann convexity argument and Qiyue Tang's preprint, and
for encouraging the preparation of this paper.

AI language models were used to assist in developing, checking, and
drafting this manuscript.

\end{document}